\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}

\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[a4paper,left=26mm,right=26mm,top=25mm,bottom=26mm,
 headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{array,booktabs,longtable,enumitem,fancyhdr}
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdfauthor={Chunqing Liu, Chuyu Liu},
 pdfkeywords={Arithmetic Tensor Geometry (ATG), integral tensor conversion,
 finite image lattices, integral genus, decidability, exact catalysis}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\allowdisplaybreaks[2]
\numberwithin{table}{section}
\numberwithin{figure}{section}
\numberwithin{equation}{section}
\newtheoremstyle{paper}{0.65em}{0.55em}{\normalfont}{}{\bfseries}{.}{0.5em}{}
\theoremstyle{paper}
\setlist{leftmargin=2em,itemsep=0.25em,topsep=0.4em,parsep=0pt}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}
 }
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}

\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Nm}{\operatorname{N}}

\newcommand{\GL}{\operatorname{GL}}

\newcommand{\Gen}{\operatorname{Gen}}
\newcommand{\Conv}{\operatorname{Conv}}
\newcommand{\Iso}{\operatorname{Iso}}

\newcommand{\cE}{\mathcal E}
\newcommand{\cM}{\mathcal M}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\hypersetup{pdftitle={Finite Image Lattices and Decidability of Integral Tensor Conversion in Equal Effective Formats}}
\title{Finite Image Lattices and Decidability of\\Integral Tensor Conversion\\in Equal Effective Formats}
\author{Chunqing Liu\qquad Chuyu Liu}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For integral tensors with the same effective site dimensions, we prove a
canonical finite decomposition of exact conversion into integral isomorphism
problems. The target contraction lattices bound every site image; a joint
tensor containment condition selects the compatible tuples. On the saturated effective supports, the classification preserves all
images, Smith invariants, and source-automorphism fibres. Within a fixed rational orbit it yields a complete finite
local--global obstruction, with no connectedness assumption on the
stabilizer. For a fixed source, the local--global principle holds for every
target of that rational type exactly when its integral genus has one class.
The Grunewald--Segal orbit algorithm then gives a terminating decision
procedure, also for a specified finite nonzero catalyst and a specified
positive common denominator. We study the induced conversion order, compute
ordered ideal-divisor criteria for composition tensors, and determine an
explicit strict obstruction with nine locally feasible images and an empty
global source fibre. Finally, local Smith profiles bound the change in the
simultaneous adelic comparison loss. An exact algebraic-witness argument
justifies the use of local maps in the comparison functionals. The arithmetic
orbit algorithm, adelic class-number theory, and simultaneous comparison
theorem are classical or previously established inputs; the results here
concern the finite structure of actual integer conversions.
\end{abstract}
\section{Introduction}\label{sec:introduction}

An integral tensor consists of a rational multilinear array and a lattice at
each labelled site. Exact conversion asks whether integral maps at these sites
carry one array to another. The maps may have nontrivial finite cokernels.
Consequently integral isomorphism, although decidable by classical arithmetic
orbit methods, does not directly answer the conversion question.

The key observation is that the target itself bounds every possible image
lattice. Write $D_i(Y)$ for its $i$-th contraction image. If the effective
formats agree and $F:X\to Y$ is an integral conversion, then
\begin{equation}\label{eq:intro-chain}
 D_i(Y)\subseteq F_iD_i(X)\subseteq F_iL_i(X)\subseteq L_i(Y).
\end{equation}
After replacing ambient lattices by their saturated effective supports,
all these lattices have the same rank. Thus every image lies in a finite
interval of lattices. The images must also satisfy the joint tensor
containment condition. Separate sitewise containments do not imply it.

\subsection{The four main statements}
For a concise target, set
\begin{equation}\label{eq:intro-family}
 \cE(Y)=\{(N_i)_i:D_i(Y)\subseteq N_i\subseteq L_i(Y),\quad
                         Y\in\bigotimes_iN_i\}.
\end{equation}
Let $Y_N$ be the same tensor on the lattices $N_i$.
Theorem~\ref{thm:envelope} proves the natural bijection
\begin{equation}\label{eq:intro-coproduct}
 \Conv_{\Z}(X,Y)\simeq
       \coprod_{N\in\cE(Y)}\Iso_{\Z}(X,Y_N).
\end{equation}
The family is canonical and effectively enumerable. It records the full image
lattices, all Smith invariant factors, and the free action by source
automorphisms. The quotient by that action is finite; the arrow set itself
need not be finite. For tensors with unused ambient directions, support
compression preserves existence rather than the full set of ambient arrows.

Suppose also that $X$ and $Y$ are rationally isomorphic. Retain the members
of $\cE(Y)$ whose induced tensors are locally isomorphic to $X$ at every
finite prime. Their global classes define a finite map
\begin{equation}\label{eq:intro-obstruction}
 \omega_{X,Y}:\cE_X^{\mathrm{loc}}(Y)\longrightarrow\Gen_{\Z}(X),
                \qquad N\longmapsto[Y_N].
\end{equation}
Theorem~\ref{thm:finite-obstruction} identifies local solvability with a nonempty
domain and global solvability from the specified source with
$[X]\in\im\omega_{X,Y}$. The fibre counts conversions modulo source
automorphisms. Theorem~\ref{thm:restoration} proves that the local--global
principle holds for every target of the fixed rational type precisely when
the source genus has one class. Actual global and local component actions of
a disconnected stabilizer are retained throughout.

Theorem~\ref{prop:algorithm} combines the finite decomposition with the
Grunewald--Segal arithmetic orbit algorithm to decide exact integral
conversion in equal effective formats, with a witness when one exists.
A specified finite nonzero catalyst and a prescribed positive common
denominator give instances of the same theorem. It does not bound the
dimension of an unspecified catalyst.

Finally, Theorem~\ref{thm:p3-adelic-profile} relates local conversion profiles to the
simultaneous adelic comparison of OpenAI~\cite{OpenAI}. Under the same
probability laws at both endpoints, it proves
\begin{equation}\label{eq:intro-loss}
 0\le\mathcal L_\lambda(Y)-\mathcal L_\lambda(X)
 \le\lambda K_{\mathrm{loc}}(X,Y)
 \le\lambda\log\prod_i\frac{\delta_i(Y)}{\delta_i(X)},
 \qquad \delta_i(T)=[L_i(T):D_i(T)].
\end{equation}
Rational equivalence and local integral conversion everywhere are explicit
hypotheses. We justify the use of $p$-adic witnesses in functionals defined
over $\overline{\Q}$. Examples show that identical adelic measurements,
even with equal coordinate height, need not determine the global fibre.

\subsection{Arithmetic applications and earlier work}
The conversion order has finite principal lower sets, a strictly increasing
contraction-index length, and unbounded branching within one rational type.
For composition tensors over a maximal order, conversion becomes an ordered
chain of ideal divisors with simultaneous Steinitz-class equations.
Using the classical projective Hom genus and amplification map
\cite[Section~6.10]{LiuLiuP9}, we exhibit different catalytic quotients
of a four-class genus and arithmetic criteria for actual conversion.
A strict nonunimodular example has $128$ sitewise candidates, $22$ jointly
compatible tuples, and $9$ locally viable images, none having the source class.

The original arithmetic tensor geometry framework includes asymptotic
operations and two kinds of error~\cite{OpenAIATG}. Our exact model extends
the labelled three-site convention of \cite[\S1.1]{LiuLiu} to any finite
number of sites. The same nonzero catalyst is returned coefficient by
coefficient. The denominator spectra and minimum-width formulas in
\cite{LiuLiuP1} concern specified realization families and optimization over
auxiliary tensors. Here we fix the endpoints, or the actual auxiliary
tensor, and classify possible image lattices. Those spectrum and width
theorems are not hidden inputs to our structure theorem.

The orbit algorithm is due to Grunewald and Segal~\cite{GS}; a precise
uniform statement appears in \cite[Theorem~2.1 and Remark~2.2]{BoyleSteinberg}.
Integral tensor isomorphism and related algebraic isomorphism problems are
studied in \cite{GQSS}. Adelic genus classification and finiteness are
classical~\cite{Borel,ArenasCarmona}. Our contribution is the finite complete
reduction for actual conversion arrows, its pointed global obstruction,
and its quantitative consequences. No new general arithmetic orbit
algorithm, running-time improvement, or adelic class-number theorem is claimed.

All sites remain labelled. The number of sites $d$ is positive; the empty
tensor product in a one-site contraction is $\Z$. Except where zero tensors
are explicitly discussed, every tensor is nonzero and every effective site
rank is positive. The product $\boxtimes$ groups matching sites.

\section{Effective supports and finite image lattices}\label{sec:finite}

Let $X\in\bigotimes_{i=1}^d A_i$ and $Y\in\bigotimes_{i=1}^d B_i$,
where the sites are finite free $\Z$-modules. Their given bases specify
coefficient arrays. Write $A_i^\vee=\Hom_{\Z}(A_i,\Z)$.

\begin{definition}\label{def:conversion}
An integral conversion is a tuple of homomorphisms $F_i:A_i\to B_i$ with
\begin{equation}\label{eq:conversion}
                         (\bigotimes_iF_i)X=Y.
\end{equation}
It is an integral isomorphism if all $F_i$ are lattice isomorphisms. The
respective sets are $\Conv_{\Z}(X,Y)$ and $\Iso_{\Z}(X,Y)$; the latter
for $X=Y$ is $\Aut_{\Z}(X)$. Permutation of the labelled sites is excluded.
\end{definition}

Define the contraction map and its image by
\begin{equation}\label{eq:contraction-ambient}
 C_i(X):\bigotimes_{j\ne i}A_j^\vee\longrightarrow A_i,
       \qquad D_i^{\mathrm{amb}}(X)=\im C_i(X).
\end{equation}
Set
\begin{equation}\label{eq:effective-support}
 U_i(X)=\Q D_i^{\mathrm{amb}}(X),\qquad
 S_i(X)=U_i(X)\cap A_i,\qquad r_i(X)=\dim_{\Q}U_i(X).
\end{equation}
The tuple $(r_i(X))_i$ is the effective format. The tensor is
\emph{concise}, or has full support, when $U_i(X)=A_i\otimes\Q$ at every site.

\begin{lemma}[Saturated supports]\label{lem:supports}
Each $S_i(X)$ is a direct summand of $A_i$, and $X\in\bigotimes_iS_i(X)$.
On these lattices $X$ is concise. The supports and their bases are computable.
\end{lemma}
\begin{proof}
If a nonzero integer multiple of $a\in A_i$ belongs to $S_i(X)$, then
$a\in U_i(X)$ and hence $a\in S_i(X)$. The finitely generated quotient
$A_i/S_i(X)$ is torsion-free, thus free, so the exact sequence splits.
Choose bases adapted to these summands at all sites. Contraction by basis
covectors shows that every coefficient whose $i$-th index is outside the
support vanishes. Applying this at each site proves simultaneous containment.
Covectors on a direct summand extend to the ambient lattice, so the rational
contraction images on the supports are exactly the $U_i(X)$.
Rational elimination, followed by saturation using Smith or Hermite normal
form, computes the support lattices and integral complements.
\end{proof}

\begin{proposition}[Equal effective formats]\label{prop:effective}
For nonzero tensors with $r_i(X)=r_i(Y)$ at every site, an ambient integral
conversion exists if and only if one exists on the saturated supports.
Restriction sends every ambient conversion to an effective conversion;
every effective conversion extends integrally to the ambient sites.
\end{proposition}
\begin{proof}
Naturality of contraction gives $U_i(Y)\subseteq F_iU_i(X)$.
Equal effective ranks force equality and injectivity on $U_i(X)$.
Since $F_i$ is integral, $F_iS_i(X)\subseteq S_i(Y)$, and restriction
preserves the tensor equation. Conversely, choose an integer complement
to $S_i(X)$, extend an effective map by zero there, and include the image
into $B_i$. The equation is preserved because $X$ lies on its supports.
\end{proof}

This is an existence equivalence, not a bijection of all ambient arrows.
For chosen complements $A_i=S_i(X)\oplus C_i$, extensions of a fixed
effective arrow are parametrized by $\prod_i\Hom_{\Z}(C_i,B_i)$.
An unused coordinate can therefore be dilated without changing the tensor.
All subsequent arrow counts concern concise effective objects.

Henceforth put $L_i(X)=S_i(X)$, or use any specified concise realization, and set
\begin{equation}\label{eq:contraction}
 D_i(X)=\im\left(\bigotimes_{j\ne i}L_j(X)^\vee\longrightarrow L_i(X)\right),
 \qquad \delta_i(X)=[L_i(X):D_i(X)].
\end{equation}
Conciseness makes the indices finite and positive, but need not make them one.
In bases $D_i(X)$ is the column lattice of the $i$-th flattening.

\begin{lemma}[Contraction bound]\label{lem:bound}
For concise equal-format tensors, each site map in an integral conversion
is rationally invertible and satisfies
\begin{equation}\label{eq:inclusions}
 D_i(Y)\subseteq F_iD_i(X)\subseteq F_iL_i(X)\subseteq L_i(Y),
 \qquad \delta_i(X)|\det F_i|\mid\delta_i(Y).
\end{equation}
The inclusion chain itself does not require equal ranks.
\end{lemma}
\begin{proof}
Contraction on decomposable covectors, hence on their span, gives
\begin{equation}\label{eq:contraction-naturality}
 C_i(Y)=F_i\circ C_i(X)\circ\bigotimes_{j\ne i}F_j^\vee.
\end{equation}
The precomposition is integral, giving the image inclusions. Surjectivity
of the target contraction over $\Q$ forces full target rank of $F_i$.
Equal ranks then imply injectivity. Multiplicativity of finite indices gives
\begin{equation}\label{eq:index-factorization}
 [L_i(Y):F_iD_i(X)]
 =[L_i(Y):F_iL_i(X)]\,[F_iL_i(X):F_iD_i(X)]
 =|\det F_i|\delta_i(X).
\end{equation}
The first containment makes this index divide $\delta_i(Y)$.
\end{proof}

\begin{corollary}\label{cor:equal}
Every integral self-conversion of a concise tensor is an isomorphism.
If concise equal-format $X,Y$ satisfy $\delta_i(X)=\delta_i(Y)$ for every
site, every conversion $X\to Y$ is an isomorphism.
\end{corollary}
\begin{proof}
The divisibility in \eqref{eq:inclusions} forces $|\det F_i|=1$.
\end{proof}

\begin{definition}[Compatible image family]\label{def:envelope}
For a concise target, define
\begin{equation}\label{eq:envelope}
 \cE(Y)=\{(N_i)_i:D_i(Y)\subseteq N_i\subseteq L_i(Y),\quad
                                  Y\in\bigotimes_iN_i\}.
\end{equation}
The tensor product of the inclusions is injective, so $Y_N$ is the unique
tensor on the $N_i$ mapping to $Y$.
\end{definition}

\begin{theorem}[Finite image-lattice structure]\label{thm:envelope}
For concise equal-format integral tensors, there is a natural bijection
\begin{equation}\label{eq:finite-decomposition}
 \Conv_{\Z}(X,Y)\simeq\coprod_{N\in\cE(Y)}\Iso_{\Z}(X,Y_N).
\end{equation}
The family is finite and effectively enumerable. Source automorphisms act
freely by precomposition, and
\begin{equation}\label{eq:source-orbits}
 \Conv_{\Z}(X,Y)/\Aut_{\Z}(X)
       \simeq\{N\in\cE(Y):Y_N\simeq_{\Z}X\}.
\end{equation}
Modulo both endpoint automorphism groups, the arrows correspond to target
automorphism orbits on this successful family. On the fibre of $N$, the
full Smith list of $F_i$ is that of $N_i\hookrightarrow L_i(Y)$.
\end{theorem}
\begin{proof}
Set $N_i=F_iL_i(X)$. The contraction bound gives the separate containments
and the tensor equation gives joint containment. Each $F_i:L_i(X)\to N_i$
is injective and surjective, hence an integer isomorphism. These maps
identify $X$ with $Y_N$. Conversely, compose an isomorphism to $Y_N$
with the site inclusions. Its image tuple is exactly $N$.
These constructions are inverse and commute with endpoint isomorphisms.

Intermediate lattices correspond to subgroups of the finite groups
$L_i(Y)/D_i(Y)$. Enumerate them, choose column Hermite basis matrices
$B_i$, and test coefficientwise integrality of
\begin{equation}\label{eq:image-coordinates}
                         (\bigotimes_iB_i^{-1})Y.
\end{equation}
This is a finite exact enumeration. Two isomorphisms to the same $Y_N$
differ by one unique source automorphism. Distinct image tuples cannot be
identified by precomposition, and injectivity proves freeness. Target
automorphisms act by sending each image lattice to its image under that
automorphism. Finally, in bases $F_i=B_iU_i$ with $U_i$ unimodular, which
preserves all Smith invariant factors.
\end{proof}

\begin{example}[Joint containment and arrow multiplicity]\label{ex:joint}
For the rank-one tensor $Y=p$ at $d\ge2$ sites, $D_i(Y)=p\Z$.
The tuple $N_i=p\Z$ satisfies all separate containments but has tensor
product $p^d\Z$, which does not contain $p$. Joint containment is essential.
The two-site tensor $I_2$ illustrates a different distinction: it has one
compatible image tuple and infinitely many self-arrows $(U,U^{-\mathsf t})$
with $U\in\GL_2(\Z)$, but only one source-automorphism orbit.
\end{example}

\begin{remark}[Finite filters]\label{rem:filters}
For a successful tuple, $[L_i(Y):N_i]\delta_i(X)\mid\delta_i(Y)$, and
$N_i/D_i(Y)$ surjects onto $L_i(X)/D_i(X)$. The full flattening Smith
lists of $Y_N$ must also equal those of $X$. These conditions are filters,
not sufficient isomorphism tests. The lists $(1,1,p^2)$ and $(1,p,p)$
already have equal products and nonisomorphic cokernels.
If all $N_j$ except $N_i$ are fixed, let
\begin{equation}\label{eq:conditional-contraction}
 B_i(N)=\im\left(\bigotimes_{j\ne i}N_j^\vee
                     \xrightarrow{Y}L_i(Y)\otimes\Q\right).
\end{equation}
In bases joint containment is exactly $B_i(N)\subseteq N_i$.
For a compatible tuple $D_i(Y_N)=B_i(N)$. A source with primitive
$i$-th contraction therefore forces $N_i=B_i(N)$.
\end{remark}

\section{The finite local--global obstruction}\label{sec:local-global}
Throughout this section the tensors are concise and have the same labelled
site ranks. The notation $\operatorname{Gen}_{\mathbb Z}(X)$ means the set of
integral isomorphism classes which are rationally isomorphic to $X$ and
isomorphic to $X$ over every $\mathbb Z_p$. Rational equivalence is a separate
hypothesis; it is not inferred from the existence of local conversions.

\begin{lemma}[Patching compatible image lattices]\label{lem:patch-images}
For every concise integral tensor $Y$, completion induces a bijection
\begin{equation}\label{eq:descent-display-1}
\mathcal E(Y)\longrightarrow\prod_p\mathcal E_p(Y).
\end{equation}
Only primes dividing $\prod_i\delta_i(Y)$ have nonsingleton factors.
\end{lemma}
\begin{proof}
The finite group $L_i(Y)/D_i(Y)$ is the direct sum of its primary subgroups.
Subgroups therefore correspond to independent subgroups of its primary
parts. Under completion, the $p$-primary part identifies with
$L_i(Y)_{\mathbb Z_p}/D_i(Y)_{\mathbb Z_p}$, because contraction commutes
with this flat scalar extension. This patches the intermediate lattices,
uniquely, at every site. For a patched tuple $N$, choose integral bases and
let $B_i$ be its inclusion matrices. The coefficients of
$(\bigotimes_i B_i^{-1})Y$ are rational. They are integral if and only if
they lie in $\mathbb Z_p$ for every prime $p$. Thus the joint tensor
condition also patches. At primes not dividing the displayed product,
all intermediate lattices are forced to be the full site lattices.
\end{proof}

Assume now $X\simeq_{\mathbb Q}Y$. Define
\begin{equation}\label{eq:descent-display-2}
\mathcal E_X^{\mathrm{loc}}(Y)=
 \{N\in\mathcal E(Y):(Y_N)_{\mathbb Z_p}
          \simeq X_{\mathbb Z_p}\text{ for every prime }p\}.
\end{equation}
Every $Y_N$ has the rational type of $Y$, since every $N_i$ has full rank.
Consequently there is a well-defined finite map
\begin{equation}\label{eq:finite-obstruction-map}
 \omega_{X,Y}:\mathcal E_X^{\mathrm{loc}}(Y)
       \longrightarrow\operatorname{Gen}_{\mathbb Z}(X),
       \qquad N\longmapsto[Y_N].
\end{equation}

\begin{theorem}[The complete obstruction and its fibres]
\label{thm:finite-obstruction}
For rationally equivalent concise tensors of equal format:
\begin{enumerate}
\item Integral conversions $X\to Y$ exist over every $\mathbb Z_p$ if
      and only if $\mathcal E_X^{\mathrm{loc}}(Y)$ is nonempty.
\item An integral conversion over $\mathbb Z$ exists if and only if
      $[X]\in\operatorname{im}\omega_{X,Y}$.
\item There is a natural bijection
\begin{equation}\label{eq:descent-display-3}
\operatorname{Conv}_{\mathbb Z}(X,Y)/\operatorname{Aut}_{\mathbb Z}(X)
       \simeq\omega_{X,Y}^{-1}([X]),
\end{equation}
      where the group acts by precomposition. In particular the fibre
      cardinality is the exact number of conversion classes for a fixed
      target, before quotienting by target automorphisms.
\item Under the stated rational-equivalence promise, the domain, its
      reconstructed tensors, their integral isomorphism relations, and
      the distinguished fibre are effectively computable.
\end{enumerate}
\end{theorem}
\begin{proof}
A local conversion determines a local image tuple by the finite
image-lattice theorem over $\mathbb Z_p$. Choose such a tuple at each
prime and patch it by Lemma~\ref{lem:patch-images}. Its reconstructed
tensor is locally isomorphic to $X$, which proves the forward direction
of (1). Conversely, a member of the domain supplies the local
isomorphisms followed by the image inclusions. The global image-lattice
bijection proves (2). Its source-automorphism torsors prove (3); no
choice of a representative for the source genus changes this argument.

For (4), compute the finite family $\mathcal E(Y)$. A rational
isomorphism $g:X\to Y$ gives a finite exceptional set containing the
prime divisors of $\prod_i\delta_i(Y)$ and all denominators of the
entries of $g_i$ and $g_i^{-1}$. Outside this set $g$ is unimodular over $\mathbb Z_p$
and every image tuple is the full tuple, so the local test is automatic.
At each exceptional prime, local isomorphism of $X$ and $Y_N$ is an
existential formula over $\mathbb Q_p$: require entries of the matrices
$F_i$ in $\mathbb Z_p$, the tensor equations, and variables $z_i\in\mathbb Z_p$
satisfying $z_i\det F_i=1$. Membership $x\in\mathbb Z_p$ is itself a ring
formula: $1+px^2$ is a square in $\mathbb Q_p$ for odd $p$, and
$1+8x^2$ is a square for $p=2$. Indeed a nonnegative valuation gives
a square by Hensel's lemma; a negative valuation gives an odd negative
valuation of the expression, except when $p=2$ and $v_2(x)=-1$, in
which case the expression is $3$ modulo $8$ and cannot be a square.
Thus all coefficients in this sentence are rational, and quantifier
elimination and the decidable theory of $\mathbb Q_p$ give a terminating
local test \cite{Macintyre,Denef}. If rational equivalence is
promised without a witness, enumeration of rational invertible matrix
tuples eventually finds $g$. Finally the arithmetic orbit algorithm
compares every pair in the finite reconstructed list and compares each
with $X$ \cite{GS,BoyleSteinberg}. This computes the pointed finite
image; it does not require an algorithm listing an entire arbitrary
stabilizer genus.
\end{proof}

\begin{corollary}[Globalizing after changing a genus representative]
\label{cor:change-representative}
Under the hypotheses of Theorem~\ref{thm:finite-obstruction}, if local
conversions exist everywhere, there are global conversions $X'\to Y$
and $X\to Y'$ with
$[X']\in\operatorname{Gen}_{\mathbb Z}(X)$ and
$[Y']\in\operatorname{Gen}_{\mathbb Z}(Y)$.
\end{corollary}
\begin{proof}
For the first assertion, take $X'=Y_N$ for any member of the nonempty
domain of $\omega_{X,Y}$. For the second, regard the local conversion
maps as rational isomorphisms and pull the target lattices back to the
rational source spaces. The resulting local lattices contain the source
lattices. We may choose the given rational isomorphism at almost all
primes, where it is integral unimodular. The local lattices are therefore
standard almost everywhere and patch to global full lattices containing
the source. On these lattices the source rational tensor is integral,
locally isomorphic to $Y$, and reached by inclusion from $X$.
\end{proof}

\subsection{The classical genus and the actual component action}
Fix a rational tensor $T$ in the common orbit, set
$G=\prod_i\operatorname{GL}(V_i)$, and put
\begin{equation}\label{eq:descent-display-4}
H=\operatorname{Stab}_G(T),\qquad
 \Gamma=H(\mathbb Q),\qquad D=H(\mathbb A_f).
\end{equation}
An integral realization is a tuple of full lattices $L_i\subset V_i$
with $T\in\bigotimes_i L_i$. Its global isomorphisms are elements of
$\Gamma$ carrying one lattice tuple onto the other. Let
$K_L=\{h\in D:h\widehat L_i=\widehat L_i\text{ for all }i\}$.

\begin{proposition}[Classical genus description]\label{prop:genus-classes}
The genus of $L$ has class set
\begin{equation}\label{eq:descent-display-5}
\Gamma\backslash D/K_L.
\end{equation}
The class of $a\in D$ reconstructs the lattices
$V_i\cap a_i\widehat L_i$, and the automorphism group at this object is
$\Gamma\cap aK_La^{-1}$. This class set is finite, whether or not $H$
is connected.
\end{proposition}
\begin{proof}
Local tensor isomorphisms give the adelic element $a$. The tuple is
standard at almost all primes; intersection with the rational spaces
patches it uniquely. Right multiplication by $K_L$ leaves the lattices
unchanged, while left multiplication by $\Gamma$ is precisely global
isomorphism. The stabilizer formula follows from the same action.
Finiteness is Borel's class-number theorem, including its disconnected
case \cite[Theorem~5.1]{Borel}; replacing the standard lattice stabilizer
by a commensurable compact open subgroup preserves finiteness.
\end{proof}

This is the classical genus description, not a new class-number theorem.
The contribution of \eqref{eq:finite-obstruction-map} is to attach a finite
family of actual conversion images, with its distinguished source fibre,
to this class set. Similarly, cohomological descriptions of lattice genera
are classical \cite[Definition~5.18 and Proposition~5.19]{ArenasCarmona}.
We retain the automorphism groups when working with the corresponding
action groupoid; passing to its class set discards that information.

For precision in the disconnected case, write
\begin{equation}\label{eq:descent-display-6}
\Gamma^\circ=H^\circ(\mathbb Q),\quad
 D^\circ=H^\circ(\mathbb A_f),\quad
 \Pi=D/D^\circ,\quad
 F=\operatorname{im}(\Gamma\to\Pi),\quad
 \Omega=\Pi/\pi(K_L).
\end{equation}
Here $\pi:D\to\Pi$ is the quotient map. These are the actual images
of rational and adelic points. In particular $\Pi$ need not be a finite
geometric component group. The group $F=\Gamma/\Gamma^\circ$ is finite.
For $\omega\in\Omega$, choose a representative $d\in D$ and set
$K_d^\circ=D^\circ\cap dK_Ld^{-1}$.

\begin{proposition}[Marked fibres and their descent action]
\label{prop:actual-components}
There is a decomposition of finite sets
\begin{equation}\label{eq:marked-fibres}
 \Gamma^\circ\backslash D/K_L
  =\coprod_{\omega\in\Omega}
      \Gamma^\circ\backslash D^\circ/K_d^\circ,
 \qquad [x]\longmapsto[xd].
\end{equation}
The unmarked genus is the quotient of this marked set by $F$.
If $f\in F$ stabilizes $\omega$, choose a rational lift $\gamma$
and $k_f\in K_L$ with $\pi(\gamma d)=\pi(dk_f)$. Then its action
on the marked fibre is
\begin{equation}\label{eq:actual-component-action}
 [x]\longmapsto[(\gamma x\gamma^{-1})r_f],\qquad
 r_f=\gamma d k_f^{-1}d^{-1}\in D^\circ.
\end{equation}
\end{proposition}
\begin{proof}
The fibre over $\omega$ consists exactly of cosets $xdK_L$ with
$x\in D^\circ$. Two such cosets are equivalent under $\Gamma^\circ$
exactly when their $x$-coordinates represent the same displayed double
coset. This proves \eqref{eq:marked-fibres}. The map from the marked
set to $\Gamma\backslash D/K_L$ has fibres of cardinality at most
$[\Gamma:\Gamma^\circ]$, so Borel finiteness proves that the marked
set, and hence its quotient $\Omega$, is finite. Taking the remaining
$F$-orbits gives the unmarked set. Finally factor
$\gamma xd=(\gamma x\gamma^{-1})r_fdk_f$. This proves
\eqref{eq:actual-component-action}; its origin as the actual left
$\Gamma$-action proves independence of the lifts and the group law.
\end{proof}

The marked fibre is a double-coset set and need not be an abelian group.
An affine action on an ideal class group is available only after a
separate identification with such a group. In particular independent
local component symmetries cannot be replaced by a single global
symmetry without proving that it exists.

\begin{theorem}[Exact local--global restoration]\label{thm:restoration}
For a fixed concise integral tensor $X$, the following are equivalent:
\begin{enumerate}
\item Every target of the same rational type that is locally reachable
      at every prime is globally reachable from $X$.
\item For every such target, each viable tuple of local source images
      is the image tuple of a global conversion, up to independent
      local source automorphisms.
\item $\operatorname{Gen}_{\mathbb Z}(X)$ is a singleton.
\item $D=\Gamma K_X=\overline\Gamma K_X$.
\end{enumerate}
Equivalently, $F$ is transitive on $\Omega$ and the stabilizer of
$\omega_0=\pi(K_X)$ is transitive on the marked fibre over $\omega_0$.
\end{theorem}
\begin{proof}
If the genus is a singleton, every member of every nonempty domain
$\mathcal E_X^{\mathrm{loc}}(Y)$ maps to $[X]$, so its exact image
placement globalizes. Thus (3) implies (2), which implies (1).
Conversely apply (1) to any tensor in the genus of $X$. The local
isomorphisms force equality of every contraction index. The contraction
bound then forces every global site map to have determinant of absolute
value one. A global conversion is therefore an integral isomorphism,
so (1) implies (3). The double quotient gives (3) if and only if
$D=\Gamma K_X$. Since $K_X$ is open, every coset meeting
$\overline\Gamma$ meets $\Gamma$; this proves (4). The last assertion
is the elementary transitivity criterion for the action in
Proposition~\ref{prop:actual-components}.
\end{proof}

\subsection{Strong approximation after removing the scalar gauge}
The central split torus
\begin{equation}\label{eq:descent-display-7}
\mathcal Z=\{(s_i I_{n_i})_i:\prod_i s_i=1\}
       \simeq\mathbb G_m^{d-1}
\end{equation}
is contained in every tensor stabilizer. For $d\ge2$ the full stabilizer
cannot therefore be semisimple. Strong approximation is appropriately
applied after quotienting this torus.

\begin{proposition}[Scalar gauge and strong approximation]
\label{prop:scalar-gauge}
Let $K\subset H(\mathbb A_f)$ be the full stabilizer of an integral
lattice tuple or a lattice flag (in particular it contains
$\mathcal Z(\widehat{\mathbb Z})$). Set
$\overline H=H/\mathcal Z$ and let $\overline K$ be the image of $K$.
The quotient map induces a bijection
\begin{equation}\label{eq:descent-display-8}
H(\mathbb Q)\backslash H(\mathbb A_f)/K
 \longrightarrow
 \overline H(\mathbb Q)\backslash
 \overline H(\mathbb A_f)/\overline K.
\end{equation}
If $H^\circ/\mathcal Z$ has strong approximation away from infinity,
every marked fibre in \eqref{eq:marked-fibres} is a singleton. In that
case the local--global principle of Theorem~\ref{thm:restoration}
holds precisely when $F$ is transitive on $\Omega$.
\end{proposition}
\begin{proof}
Hilbert 90 for the split torus makes the quotient map surjective on
rational and local points. It is surjective on finite adelic points:
outside a finite set, a split-torus torsor over $\mathbb Z_p$ is trivial,
so integral lifts exist. Moreover
\begin{equation}\label{eq:descent-display-9}
\mathcal Z(\mathbb A_f)=
   \mathcal Z(\mathbb Q)\mathcal Z(\widehat{\mathbb Z}),
 \qquad \mathcal Z(\widehat{\mathbb Z})\subseteq K.
\end{equation}
Indeed rational scalars can match the finitely supported valuations
at the first $d-1$ sites, and their inverse product fixes the last.
Centrality permits absorption of the rational and integral factors on
the left and right, respectively, proving the bijection.
The same argument applies to every connected marked fibre, since
$\mathcal Z(\widehat{\mathbb Z})\subseteq K_d^\circ$. The image of
$K_d^\circ$ in the quotient is compact open. Strong approximation
then places a rational point in each of its adelic cosets, making
that fibre a singleton. Proposition~\ref{prop:actual-components} gives
the final statement.
\end{proof}

A standard sufficient hypothesis is that $H^\circ/\mathcal Z$ is
simply connected semisimple and each nontrivial $\mathbb Q$-simple
factor has noncompact real points \cite[Definition~3.18 and Theorem~4.16]{MilneShimura}. This is a
sufficient condition, not a necessary one. The quotient assertion above
concerns class sets; removing the gauge torus also removes central
automorphisms and does not give an equivalence of the original groupoids.

\section{Decidability, conversion order and prescribed auxiliaries}
\label{sec:algorithms}

\begin{theorem}[Terminating conversion algorithm]\label{prop:algorithm}
There is a uniform terminating algorithm for exact integral conversion of
nonzero tensors of equal effective format. For concise realizations it
produces one representative of every source-automorphism orbit and all
possible tuples of Smith lists of the site maps. A positive answer supplies
an actual integral conversion in the original ambient lattices.
\end{theorem}
\begin{proof}
Compute saturated supports by Lemma~\ref{lem:supports}. Enumerate the finite
family $\cE(Y)$ and form the integral coordinate arrays $Y_N$ using
\eqref{eq:image-coordinates}. Optional index and Smith tests from
Remark~\ref{rem:filters} discard only impossible candidates.
For each remaining array, decide whether $X\simeq_{\Z}Y_N$.
The data for this last problem are explicitly
\begin{equation}\label{eq:orbit-input}
 G=\prod_i\GL_{n_i},\qquad
 \Gamma=\prod_i\GL_{n_i}(\Z),\qquad
 V=\bigotimes_i\Q^{n_i},\qquad g\cdot T=(\bigotimes_i g_i)T.
\end{equation}
Embed $G$ as block-diagonal matrices. Its equations are rational and
explicit; the action is polynomial in the entries; $\Gamma=G(\Z)$ is
an explicit arithmetic subgroup of index one. Algorithm~A of
Grunewald--Segal applies, including the construction of an orbit witness
\cite{GS,BoyleSteinberg}. These data vary effectively with the input, so
the algorithm is uniform in the format and number of sites.
Compose each resulting isomorphism with the image inclusions. Theorem
\ref{thm:envelope} proves completeness and the Smith-profile assertion.
If an ambient witness is requested, extend on complements as in
Proposition~\ref{prop:effective}. There are finitely many candidates, and
each orbit test terminates, which proves termination of the whole procedure.
\end{proof}

The global algorithm does not require a rational isomorphism as an input.
This differs from the finite local testing procedure for
$\cE_X^{\mathrm{loc}}(Y)$, where a common rational type is assumed and
a rational witness identifies finitely many exceptional primes. Finiteness
of an arbitrary genus alone would not give an effective stopping rule for
enumeration. No such enumeration is required here, and no complexity
bound or implementation of the general orbit algorithm is asserted.

\subsection{The induced order}
\begin{theorem}[Finite principal lower sets]\label{thm:order}
Integral conversion defines a partial order on integral isomorphism classes
of concise tensors of fixed format. Its principal lower sets are finite.
If $\Omega$ counts prime factors with multiplicity, then
\begin{equation}\label{eq:length}
                     \ell(X)=\Omega\left(\prod_i\delta_i(X)\right)
\end{equation}
strictly increases along every nonisomorphic arrow.
The minimal classes are exactly those with all contraction indices one.
A minimal predecessor can be reached in at most $d$ single-site lattice
contractions.
\end{theorem}
\begin{proof}
Identity and composition give a preorder. Conversions in both directions
force $\delta_i(X)\mid\delta_i(Y)\mid\delta_i(X)$, so all site maps are
unimodular by Corollary~\ref{cor:equal}. This proves antisymmetry.
Every predecessor of $Y$ is isomorphic to one of the finitely many $Y_N$.
The divisibilities of contraction indices show monotonicity of $\ell$;
if all indices were equal, the arrow would be an isomorphism.

If $\delta_i(X)>1$, replace just its $i$-th site lattice by $D_i(X)$.
The coefficients show that the tensor remains integral. Inclusion gives a
proper predecessor, whose $i$-th contraction is primitive. Replacing another
site lattice by a smaller one enlarges its dual, so contraction images at
unchanged sites can only increase inside their fixed lattices. Primitivity
already obtained is therefore preserved. One pass through the sites suffices.
If all indices are one, $\cE(X)$ has a single member and there is no proper
predecessor.
\end{proof}

\begin{proposition}[Unbounded branching]\label{prop:branching}
For every positive integer $m$, some concise tensor of format $(2,4,4)$
has at least $m$ pairwise nonisomorphic minimal predecessors. The rational
type can be fixed independently of $m$ and is not an algebra-multiplication type.
\end{proposition}
\begin{proof}
Fix a quadratic field $E$ and its orders $O_f=\Z+fO_E$, $f\ge1$.
The scalar-action laws $O_f\times O_f^2\to O_f^2$ have primitive
contractions: multiplication by $1$ gives identity blocks at the module
sites, and multiplication of the scalar basis by a coordinate vector with
entry $1$ gives an identity minor at the first site. They are minimal.

Their integral centroids are the rings $O_f$. Indeed, the centroid of the
rational law consists of common multiplication by one element of $E$:
the identity at $1$ identifies the two module maps, and the scalar-action
identity makes them that same scalar multiplication. Preservation of all
three integral lattices is equivalent to membership in $O_f$.
Conjugation by a tensor isomorphism preserves this centroid ring. Its
discriminant is $f^2\operatorname{disc}(O_E)$, so distinct $f$ give
nonisomorphic tensors. All have the same rational type.

Any finite set of rationally isomorphic integral tensors has a common
integral successor. Choose rational sitewise isomorphisms to one integral
model $T$. For each source clear the denominators of all its site maps by
an integer $a$, giving a conversion to $a^dT$. Choose a positive common
multiple $c$ of these finitely many $a^d$ and multiply one site map by
$c/a^d$. Every source then reaches $cT$. Apply this to $m$ orders.
Unequal site dimensions exclude algebra multiplication.
\end{proof}

\subsection{A fixed catalyst and a fixed denominator}
For a specified nonzero finite integer tensor $C$, exact return means
conversion of $X\boxtimes C$ to the array $Y\boxtimes C$ with the
same $C$ at both endpoints. Maps may mix original and auxiliary coordinates.

\begin{proposition}[Paired contraction indices]\label{prop:products}
If $X$ and $C$ are concise with site ranks $n_i,c_i$, then
\begin{equation}\label{eq:paired-indices}
 D_i(X\boxtimes C)=D_i(X)\otimes D_i(C),\qquad
 \delta_i(X\boxtimes C)=\delta_i(X)^{c_i}\delta_i(C)^{n_i}.
\end{equation}
For a specified integral catalytic arrow between equal-format $X,Y$,
\begin{equation}\label{eq:catalyst-determinant}
          |\det F_i|\mid\left(\frac{\delta_i(Y)}{\delta_i(X)}\right)^{c_i}.
\end{equation}
Existence forces $\delta_i(X)\mid\delta_i(Y)$. If the original indices
agree, every paired arrow is an integral isomorphism.
\end{proposition}
\begin{proof}
Regrouping the dual factors identifies the paired contraction with the
tensor product of the two contractions. Its image is the tensor product
of their images. The determinant of a Kronecker product gives the index
formula. Apply Lemma~\ref{lem:bound}. At every prime, positivity of
$c_i$ implies $v_p(\delta_i(Y))\ge v_p(\delta_i(X))$, proving divisibility.
The equality case follows from Corollary~\ref{cor:equal}.
\end{proof}

\begin{corollary}[Three decidable models]\label{cor:decidable-models}
For equal effective formats, each of the following problems is decidable:
uncatalyzed integral conversion; integral conversion with a specified
finite nonzero catalyst; and conversion by maps whose entries have
denominators dividing a specified positive integer $D$. A specified
catalyst and specified denominator may also be imposed together.
\end{corollary}
\begin{proof}
The first is Theorem~\ref{prop:algorithm}. For the second, saturated
supports of paired tensors are $S_i(X)\otimes S_i(C)$: they are direct
summands and their rational dimensions are $r_i(X)r_i(C)$ by the
Kronecker flattening identity. Compress and use the same theorem.
For the third, write each rational map as $A_i/D$. Then
\begin{equation}\label{eq:common-denominator}
             (\bigotimes_i A_i)X=D^dY,
\end{equation}
an integral conversion of the same effective format. Apply the theorem
also to the paired tensors when both specifications are present.
\end{proof}

If the tensors are promised rationally isomorphic, testing $D=1,2,\ldots$
finds the least feasible common denominator: clearing a rational
isomorphism guarantees termination. This conclusion uses that promise.
For three sites the factor in \eqref{eq:common-denominator} is $D^3$,
including grouped tensor powers; it is not $D^{3n}$ for $n$ copies.
The conventions agree with \cite{LiuLiu,LiuLiuP1}.
If $Y=0$, zero maps solve the problem; if $X=0\ne Y$, no maps do.
The zero catalyst and $D=0$ are excluded. These decidability statements
neither decide an unknown unbounded-dimensional catalyst nor cover
general conversions that lower an effective site rank.

\section{Composition tensors and ordered ideal chains}\label{sec:composition}

Let \(E\) be a number field, \(S=O_E\), \(C=\Cl(S)\), and
\(\Gamma_E=\Aut_{\Q}(E)\). For projective \(S\)-modules \(P,Q,R\) of
positive ranks \(a,b,c\), write
\begin{equation}\label{eq:composition-display-1}
B(P,Q,R):\Hom_S(Q,P)\times\Hom_S(R,Q)\longrightarrow\Hom_S(R,P),
                         \qquad (A,B)\longmapsto AB.
\end{equation}
Its integer coefficient tensor has two input sites:
\(\Hom_S(Q,P)^\vee\) and \(\Hom_S(R,Q)^\vee\).
The output site is \(\Hom_S(R,P)\). All duals are over \(\Z\).
The coefficient action on the two input sites is thus the dual of the
backward bilinear input maps; the output action is the forward output map.
Each site has full support: elementary matrices separate either input
and their products span the output over \(E\). All ranks are positive.
Unless the three site dimensions agree, the law is not multiplication
in any algebra. Write \(\cM_{a,b,c}\) for the corresponding composition
tensor over \(\Z\) with scalar algebra \(\Z\) (all vertex modules free).

\begin{lemma}[Rational rigidity]\label{lem:composition-isotopy}
Over \(\Q\), all forward isotopies of composition have the form
\begin{equation}\label{eq:composition-display-2}
F(A)=U\sigma(A)V^{-1},\quad
 G(B)=V\sigma(B)W^{-1},\quad
 H(C)=U\sigma(C)W^{-1},
\end{equation}
with invertible matrices \(U,V,W\) over \(E\) and one
\(\sigma\in\Gamma_E\). The ambiguity in the three matrices is a common
scalar. Over \(\Q_p\) the same statement holds with
\(E_p=E\otimes\Q_p\) and \(\sigma\in\Aut_{\Q_p}(E_p)\).
\end{lemma}
\begin{proof}
Recover the middle adjoint algebra from pairs of rational linear maps
\((D,L)\) satisfying \(D(A)B=AL(B)\). Inserting matrix units shows that
\(D\) preserves each individual row and \(L\) each individual column.
For a row \(x\) and column \(y\), the identity is
\(D_i(x)y=xL_j(y)\). Substituting the standard basis columns gives
\(D_i(x)=xM\), with a matrix \(M\) independent of \(i,j\); substituting
the standard basis rows gives \(L_j(y)=My\). Allowing arbitrary field
scalars in these substitutions proves this also for initially
\(\Q\)-linear maps. The multiplication on pairs is \((D,L)(D',L')=(D'\circ D,L\circ L')\); with this convention the algebra is precisely \(M_b(E)\).

An isotopy acts on this algebra by conjugation. Its action on the center
is one \(\sigma\). Remove it. The remaining automorphism of \(M_b(E)\)
is inner: the images of the diagonal matrix units project onto
one-dimensional summands, and applying the images of \(e_{i1}\) to a
nonzero vector in the first summand constructs an implementing basis.
After undoing this conjugation, the two input maps commute with the
right and left matrix-unit actions and with the center. They are therefore left and right
multiplication by invertible matrices, respectively. Products span the
output, determining its map. The same proof applies factorwise to the
\'etale algebra \(E_p\), including permutations of isomorphic factors.
The common scalar kernel is immediate from the matrix units.
\end{proof}

The field-linear assertion is classical
\cite{Wilson,Burichenko}; the adjoint viewpoint is also developed in
\cite{BrooksbankWilson}. Our proof fixes the variance and all rank-one
boundary cases needed below. A transpose would reverse the order of the
two labelled inputs and is not an additional symmetry here.

The marked part of the following maximal-order genus calculation is the field case of
\cite[Section~6.10, equation~(6.48)]{LiuLiuP9}. We recall its proof to
specify the full unmarked class set used by the ordered conversion
criterion.

\begin{theorem}[The full composition genus]\label{thm:composition-genus}
The integral genus of \(B(S^a,S^b,S^c)\) is
\begin{equation}\label{eq:steinitz-quotient}
 \Gamma_E\backslash D_{a,b,c},\qquad
 D_{a,b,c}=C^3/\{(\ell^a,\ell^b,\ell^c):\ell\in C\}.
\end{equation}
Coordinates are the Steinitz classes of \(P,Q,R\).
The marked class number is
\begin{equation}\label{eq:composition-display-3}
|C|^2\,|C[\gcd(a,b,c)]|.
\end{equation}
All representatives and their structure constants are effectively
constructible by ordinary ideal arithmetic.
\end{theorem}
\begin{proof}
Choose a rational identification of a member of the genus. At every
prime Lemma~\ref{lem:composition-isotopy} describes its bilinear
lattices as the three Hom lattices of
\(U_pS_p^a,V_pS_p^b,W_pS_p^c\). The automorphism part preserves \(S_p\);
it need not be the restriction of one global automorphism. These
vertex lattices may be chosen standard almost everywhere: wherever the
transported site lattices are standard, use the identity local
identification and identity vertex maps. They therefore patch to
projective \(S\)-modules \(P,Q,R\). Completion commutes with Hom for
finite projectives, recovering the original lattices. Conversely every
such triple is locally standard.

To identify the ambiguity, work at a prime ideal of \(S\), with one
vertex triple made standard. The left and right multiplier rings of
\(\Hom(Q',P')\) are \(\End(P')\) and \(\End(Q')\): the images of maps
from a basis of \(Q'\) generate \(P'\), and similarly on the other
side. Equality of Hom lattices therefore makes these the full standard
matrix rings. Matrix units force \(P'=uS_{\mathfrak p}^a\) and
\(Q'=vS_{\mathfrak p}^b\); equality of the Hom lattice forces
\(uS_{\mathfrak p}=vS_{\mathfrak p}\). The other edge gives the same
scalar ideal for \(R'\). These ideals patch to one fractional ideal.
Applying rational rigidity first proves that two arbitrary triples
give isomorphic labelled tensors exactly when, after one global
\(\sigma\), their three modules differ by a common line-ideal twist.

Steinitz classification now yields \eqref{eq:steinitz-quotient}.
One elementary proof of that classification projects a torsion-free
module successively to invertible ideals; projectivity splits the
surjections. For ideals scaled to coprime integral representatives,
addition gives \(I\oplus J\simeq S\oplus IJ\), since
\(I\cap J=IJ\). Induction leaves only rank and determinant class.
The kernel of the simultaneous twist map \(C\to C^3\) is
\(C[\gcd(a,b,c)]\), giving the count. Representatives such as
\(S^{a-1}\oplus I\) give a finite construction.
\end{proof}

\subsection{The exact weighted conversion criterion}
For this subsection index vertices in path order. Let \(X_i,Y_i\)
be finite projective \(S\)-lattices of the same positive ranks \(n_i\),
\(1\le i\le3\), identified rationally with \(E^{n_i}\), and put
\(H_{ij}(X)=\Hom_S(X_i,X_j)\), \(c(X_i)=[\det_S X_i]\).
At a prime ideal \(\mathfrak p\), write \(\operatorname{ord}_{\mathfrak p}\)
for the integer ideal exponent, so that
\(\operatorname{ord}_{\mathfrak p}(p)=e_{\mathfrak p}\).
For nonzero \(u,v\in S\), let
\begin{equation}\label{eq:composition-display-4}
T_{X,u}:H_{12}(X)\times H_{23}(X)\longrightarrow H_{13}(X),
                         \qquad (A,B)\longmapsto uBA.
\end{equation}
We use additive notation in \(C\) in the next theorem.

\begin{theorem}[Ordered divisor-chain criterion]\label{thm:weighted}
An integral conversion \(T_{X,u}\to T_{Y,v}\) exists if and only if
there are \(\sigma\in\Gamma_E\), \(j\in C\), and a weakly ordered chain
of integral ideals \(D_{i,a}\), \(1\le i\le3\), \(1\le a\le n_i\),
\begin{equation}\label{eq:ideal-chain}
 D_{1,1}=S,\quad D_{i,a}\supseteq D_{j,b}\supseteq\rho S
 \quad\text{if }(i,a)\le(j,b),\qquad \rho=\sigma(v)/u\in S,
\end{equation}
in lexicographic order on \((i,a)\), such that
\begin{equation}\label{eq:class-equations}
 \sigma c(Y_i)-c(X_i)
     =n_i j+\sum_{a=1}^{n_i}[D_{i,a}],\qquad i=1,2,3.
\end{equation}
The criterion includes arbitrary rational coordinate mixing.
\end{theorem}
\begin{proof}
Write a conversion with backward input maps \(P,Q\) and forward
output map \(V\):
\begin{equation}\label{eq:weighted-law}
 V\bigl(uQ(B)P(A)\bigr)=vBA.
\end{equation}
All maps are rationally invertible by conciseness. Put
\(H=m_{u^{-1}}V^{-1}m_v\). Then \(Q(B)P(A)=H(BA)\).
Apply Lemma~\ref{lem:composition-isotopy} to \((Q,P,H)\), with composition ranks \((n_3,n_2,n_1)\). It gives
\begin{equation}\label{eq:composition-display-5}
P(A)=g_2\sigma(A)g_1^{-1},\quad
 Q(B)=g_3\sigma(B)g_2^{-1},\quad
 H(C)=g_3\sigma(C)g_1^{-1}.
\end{equation}
Solving for \(V\) gives
\begin{equation}\label{eq:composition-display-6}
V(C)=v\,\sigma^{-1}(g_3^{-1}u^{-1}Cg_1).
\end{equation}
For the embedded lattices \(A_i=g_i\sigma(Y_i)\), the three
integrality conditions are therefore exactly
\begin{equation}\label{eq:Hom-inclusions}
 H_{12}(A)\subseteq H_{12}(X),\quad
 H_{23}(A)\subseteq H_{23}(X),\quad
 \rho H_{13}(X)\subseteq H_{13}(A).
\end{equation}
This also fixes the direction of the ratio \(\rho\).

At a prime ideal \(\mathfrak p\), diagonalize \(A_i\) relative to
\(X_i\), with increasing exponents \(e_{i,a}\). Entries of
\(H_{ij}(A)\) have exponents \(e_{j,b}-e_{i,a}\).
Consequently \eqref{eq:Hom-inclusions} is equivalent to
\begin{equation}\label{eq:exponent-chain}
 e_{1,1}\le\cdots\le e_{1,n_1}\le e_{2,1}\le\cdots
 \le e_{2,n_2}\le e_{3,1}\le\cdots\le e_{3,n_3}
 \le e_{1,1}+\operatorname{ord}_{\mathfrak p}(\rho).
\end{equation}
In particular \(\rho\) is integral. Subtract \(e_{1,1}\) at every
prime. These common exponents form a fractional ideal \(J\), and the
remaining nonnegative exponents form the chain \eqref{eq:ideal-chain}.
Taking determinant classes gives \eqref{eq:class-equations}.

Conversely choose a fractional ideal \(J\) representing \(j\).
In pseudobases \(X_i=\bigoplus_a I_{i,a}x_{i,a}\), form
\begin{equation}\label{eq:construct-A}
 A_i=\bigoplus_a JD_{i,a}I_{i,a}x_{i,a}.
\end{equation}
The exponent chains hold everywhere, so all inclusions
\eqref{eq:Hom-inclusions} hold. The class equations and Steinitz
classification give isomorphisms \(\sigma(Y_i)\to A_i\).
Extend them to rational \(E\)-linear maps \(g_i\) and use the formulas
above. They are integral on the required lattices and satisfy
\eqref{eq:weighted-law}.
\end{proof}

\begin{corollary}[Finite arithmetic algorithm]\label{cor:chain-algorithm}
Let \(N=n_1+n_2+n_3\). For a fixed \(\sigma\) with integral \(\rho\),
the number of chains to test before class equations is
\begin{equation}\label{eq:composition-display-7}
\prod_{\mathfrak p\mid(\rho)}
       \binom{\operatorname{ord}_{\mathfrak p}(\rho)+N-1}{N-1}.
\end{equation}
Together with the finite field-automorphism and class groups this gives
a terminating test and a construction of witnesses.
\end{corollary}
\begin{proof}
At a prime with exponent \(r\), choose \(N-1\) weakly increasing
integers between zero and \(r\), after the forced initial zero.
These choices are independent at the finitely many relevant primes.
Test \eqref{eq:class-equations} for every \(j\in C\).
When successful, construct \eqref{eq:construct-A}. Standard constructive
Steinitz reduction gives the final maps; alternatively enumerate
rational \(E\)-linear maps and test the asserted lattice equalities.
The proved existence guarantees termination of that witness search.
\end{proof}

Over \(\Z_p\) the criterion simplifies to existence of one
\(\tau_p\in\Aut_{\Q_p}(E_p)\) with \(\tau_p(v)/u\in S_p\).
Necessity follows from \eqref{eq:exponent-chain}; sufficiency sets
all \(A_i=X_{i,p}\) after choosing local module bases. Thus the global
obstruction can arise either from incompatible local automorphisms or
from the simultaneous class equations. The local automorphisms have
not been identified with one global \(\sigma\).

\begin{proposition}[All elementary divisors]\label{prop:composition-smith}
For a successful chain, let \(r=\operatorname{ord}_{\mathfrak p}(\rho)\) and
\(d_{i,a}=\operatorname{ord}_{\mathfrak p}(D_{i,a})\). The three multisets of local
elementary exponents of the three transported Hom inclusions are
\begin{equation}\label{eq:composition-display-8}
d_{2,b}-d_{1,a},\qquad d_{3,c}-d_{2,b},\qquad
                         r+d_{1,a}-d_{3,c}.
\end{equation}
They give every possible profile. If \(\Delta_{ij}\) are the absolute
integer determinants of the three coefficient maps, then
\begin{equation}\label{eq:det-conservation}
 \Delta_{12}^{n_3}\Delta_{23}^{n_1}\Delta_{13}^{n_2}
 =\left|\frac{\Nm_{E/\Q}(v)}{\Nm_{E/\Q}(u)}\right|^{n_1n_2n_3}.
\end{equation}
\end{proposition}
\begin{proof}
Semilinear identifications may permute primes above \(p\), and the
input coefficient maps are transposes of the backward input maps.
Neither changes the resulting integer Smith lists.
The displayed exponents are exactly the entry differences in
\eqref{eq:Hom-inclusions}; the common twist cancels. Summing with
the indicated multiplicities cancels all \(d_{i,a}\), leaving
\(rn_1n_2n_3\), and taking norms proves
\eqref{eq:det-conservation}. To convert to integer Smith data, for
\(\mathfrak p\mid p\) of ramification \(e\) and residue degree \(f\),
write an exponent \(s=ae+b\), \(0\le b<e\).
Its additive quotient has \(bf\) factors of exponent \(a+1\) and
\((e-b)f\) of exponent \(a\), including zero exponents. This follows
by the successive \(p\)-power filtration. Apply it to all entries.
\end{proof}

\subsection{Prescribed composition catalysts}
The amplification map on the classical genus is recalled from
\cite[Section~6.10, equation~(6.48)]{LiuLiuP9}. The conversion statement
below also uses the equal-index criterion of Section~\ref{sec:finite}.
\begin{theorem}\label{thm:composition-catalyst}
Tensoring a member of \eqref{eq:steinitz-quotient} with
\(\cM_{d,e,f}\) induces
\begin{equation}\label{eq:composition-display-9}
D_{a,b,c}\longrightarrow D_{ad,be,cf},\qquad
                   [p,q,r]\longmapsto[p^d,q^e,r^f].
\end{equation}
An exact integral conversion between two original genus members after
this tensor product exists exactly when their images are in the same
\(\Gamma_E\)-orbit.
\end{theorem}
\begin{proof}
Kronecker rearrangement identifies the paired tensor with composition
on the vertex modules \(P^{\oplus d}\), \(Q^{\oplus e}\), and
\(R^{\oplus f}\). Taking determinant
classes gives the map; it is well defined under common ideal twists.
The full genus theorem decides integral isomorphism, allowing arbitrary
mixing at the enlarged sites. Original genus members have equal
contraction indices, so Proposition~\ref{prop:products} says that
every exact conversion here is an isomorphism.
\end{proof}

The unweighted genus is a singleton exactly when \(C=1\). Indeed a
nontrivial \(C\) gives \(|D_{a,b,c}|\ge |C|^2>1\), and its identity
is fixed by every field automorphism. Multiplying all three vertex
ranks by the exponent of \(C\) kills the entire obstruction.
More precisely the catalyst map is zero exactly when, for each
prime power \(p^v\) exactly dividing \(\exp C\), at most one of
\(d,e,f\) is not divisible by \(p^v\), and at any exceptional position
the corresponding original rank is prime to \(p\).
To prove this, project onto a cyclic direct summand of order \(p^v\).
The three independent scaled coordinate subgroups must lie in the
cyclic simultaneous-twist image. Two nonzero coordinates give
\(p\)-rank at least two and are impossible. With one coordinate,
the condition on that cyclic summand \(D\) is \(dD=adD\), which says that \(a\) is a unit at \(p\).
The same argument applies to every smaller cyclic summand.

This section concerns a single full composition tensor over a maximal order
and its projective vertex modules. The new conversion criterion is the
ordered ideal chain with its simultaneous determinant equations, rather than
the already available genus and amplification formulas. The chains describe
actual nonunimodular maps and their finite image profiles. Common line-ideal twists and
Steinitz classification are classical inputs; their role here is to turn the
finite image-lattice reduction into simultaneous ordered divisibility conditions.

\section{A four-class genus with different catalytic quotients}
\label{sec:four-classes}

Let \(S=\Z[t]\), \(t^2=-5\), and \(J=(2,1+t)\).
The identity \(J^2=(2)\) follows from the products
\(4,2+2t,-4+2t\). The norm form \(x^2+5y^2\) does not represent \(2\),
so \(J\) is nonprincipal. The imaginary quadratic Minkowski bound is
\(2\sqrt{20}/\pi<3\); the only prime ideal of norm below three is \(J\).
Thus \(\Cl(S)=C_2\), and conjugation acts trivially on it.

For ranks \((3,3,1)\), the entire genus has the four representatives
\begin{equation}\label{eq:four-reps}
 T_{xy}:
 M_3(J^{x-y})\times(J^y)^{\oplus3}\longrightarrow(J^x)^{\oplus3},
             \qquad x,y\in\{0,1\}.
\end{equation}
The coefficient format is \((18,6,6)\).
The vertex modules are \((J^x)^{\oplus3}\), \((J^y)^{\oplus3}\), and \(S\).
All flattenings are primitive. This follows locally by choosing
generators of \(J_p\), where the tensor is standard composition;
identity blocks show primitivity of that tensor.

\begin{theorem}\label{thm:four-table}
The complete equivalence classes under the specified catalysts appear in
Table~\ref{tab:composition-catalysts}. In this table equivalence is
equivalent to either direction of exact integral conversion.
For \(\cM_{1,1,k}\), the pair \(00,11\) is equivalent exactly for even \(k\).
The pair \(10,11\) is never equivalent.
\end{theorem}

\begin{table}[htbp]
\centering
\caption{Complete equivalence classes under prescribed composition catalysts.}
\label{tab:composition-catalysts}
\begin{tabular}{lll}
\toprule
Catalyst & Site dimensions & Classes of labels\\
\midrule
\(1\) & \((1,1,1)\) & four singletons\\
\(\cM_{1,1,2}\) & \((1,2,2)\) & \(\{00,11\},\ \{01,10\}\)\\
\(\cM_{1,2,1}\) & \((2,2,1)\) & \(\{00,01\},\ \{10,11\}\)\\
\(\cM_{2,2,2}\) & \((4,4,4)\) & one class\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
Compute the map of Theorem~\ref{thm:composition-catalyst} in \(C_2^3\).
With the last coordinate normalized to zero, its four inputs are
\((x,y,0)\). For \(\cM_{1,1,k}\) the simultaneous line vector is
\((1,1,k\bmod2)\); the asserted pairings follow immediately.
For the other catalysts the vectors and coordinate multipliers are
\((1,0,1)\), with the second coordinate killed, and \((0,0,0)\),
with all coordinates killed. There is no additional automorphism
quotient because conjugation is trivial on \(C_2\).
\end{proof}

The following maps make the positive assertions explicit. Put
\begin{equation}\label{eq:four-class-display-1}
Q_0=\begin{pmatrix}2&1+t\\1-t&2\end{pmatrix},\qquad\det Q_0=-2.
\end{equation}
All entries lie in \(J\), and the absolute norm of its determinant is
\([S^2:J^{\oplus2}]=4\). Hence \(Q_0S^2=J^{\oplus2}\).
Relative to bases \((1,t)\) of \(S\) and \((2,1+t)\) of \(J\),
the coordinate matrix is
\begin{equation}\label{eq:R0}
 R_0=\begin{pmatrix}
 1&-1&0&-3\\0&2&1&1\\1&2&1&-1\\-1&1&0&2
 \end{pmatrix},\qquad \det R_0=1.
\end{equation}
For \(00\to11\) with \(\cM_{1,1,2}\), the forward bilinear maps are
\((I_{18},I_3\otimes R_0,I_3\otimes R_0)\), in row--copy--field
order. For \(xy\to(1-x)(1-y)\), the field formulas are
\begin{equation}\label{eq:four-class-display-2}
F(A)=2^{y-x}A,\quad
 G(B)=2^{-y}BQ_0^{\mathsf t},\quad
 H(C)=2^{-x}CQ_0^{\mathsf t}.
\end{equation}
They are integral isomorphisms on the indicated ideal lattices.
For \(x0\to x1\) under \(\cM_{1,2,1}\), use vertex maps
\(U=I_3,V=I_3\otimes Q_0,W=1\).
For \(00\to xy\) under \(\cM_{2,2,2}\), use
\(U=(I_3\otimes Q_0)^x,V=(I_3\otimes Q_0)^y,W=I_2\).
For forward bilinear isomorphisms \(F,G,H\), the coefficient isomorphism
is \(((F^{-1})^{\mathsf t},(G^{-1})^{\mathsf t},H)\). This follows by
writing the target bilinear law as \(H\circ B\circ(F^{-1},G^{-1})\).
The displayed maps therefore give exact coefficient-tensor return.

\subsection{One source, one catalyst, indistinguishable targets}
Use bases \((1,t)\) for \(S\), \((2,1+t)\) for \(J\), and
\((1,(1+t)/2)\) for \(J^{-1}\). The squared coefficient Frobenius norms
of \(T_{00},T_{01},T_{10},T_{11}\) are
\begin{equation}\label{eq:four-class-display-3}
252,\quad117,\quad153,\quad153.
\end{equation}
Replace the first-site bilinear basis of \(T_{01}\) by
\((1,(t-1)/2)\), and call the resulting array \(T'_{01}\).
The elementary product table in the output basis \((1,t)\) is
\begin{equation}\label{eq:four-class-display-4}
(2,0),\quad(1,1),\quad(-1,1),\quad(-3,0).
\end{equation}
This table has squared norm \(17\); the nine copies in the full array give \(9\cdot17=153\). In fact \(T'_{01},T_{10},T_{11}\)
have the same multiset of absolute coefficients.

\begin{corollary}\label{cor:fixed-catalyst-separation}
Fix source \(T_{10}\) and catalyst \(C=\cM_{1,1,2}\).
The targets \(T'_{01}\) and \(T_{11}\) have the same local integral
type at every prime, the same flattening Smith lists, and the same
coordinate Frobenius height. Nevertheless
\begin{equation}\label{eq:four-class-display-5}
T_{10}\boxtimes C\longrightarrow T'_{01}\boxtimes C,
 \qquad
 T_{10}\boxtimes C\not\longrightarrow T_{11}\boxtimes C.
\end{equation}
All geometric and local functionals admitted by the simultaneous
adelic comparison agree on the two targets, and on their paired
targets.
\end{corollary}
\begin{proof}
The catalytic statements are exactly Theorem~\ref{thm:four-table}.
Local isomorphisms use generator \(1\) of \(J_p\) for \(p\ne2\),
and \(1+t\) at \(2\). These give rational matrices integral with
integral inverses at the indicated places, proving the measurement
assertion directly by monotonicity in both directions; see
Section~\ref{sec:p3-adelic}. The basis change is unimodular, and the four
displayed products give the height calculation. The paired squared
norms are both \(306\).
\end{proof}

\section{A strict conversion obstruction and its complete finite fibre}
\label{sec:strict}

We distinguish conversion from isomorphism by an example in which a source
$T$ reaches a positive target $Y$ and admits local arrows to a negative
target $U$ at every prime. The two targets are locally isomorphic and admit
coordinates of equal Frobenius height. We determine both complete finite
obstruction maps, including their multiplicities.

Use $S=\Z[t]$, $t^2=-5$, $P=(2,1+t)$, and matrices
\begin{equation}\label{eq:strict-basic-matrices}
 J=\begin{pmatrix}0&-5\\1&0\end{pmatrix},\quad
 B=\begin{pmatrix}2&1\\0&1\end{pmatrix},\quad
 C=\begin{pmatrix}1&-1\\0&2\end{pmatrix},\quad
 D=\begin{pmatrix}0&-3\\1&1\end{pmatrix},\quad
 E=\begin{pmatrix}1&3\\-1&0\end{pmatrix}.
\end{equation}
Thus $C=2B^{-1}$, $D=B^{-1}(I_2+J)$ and $E=3D^{-1}$.
The matrix of multiplication by $t$ on the ideal basis $(2,1+t)$ is
\begin{equation}\label{eq:strict-ideal-action}
 J_P=B^{-1}JB=\begin{pmatrix}-1&-3\\2&1\end{pmatrix},\qquad
 D_r(A)=I_r\otimes A.
\end{equation}
A witness in this section is written in bilinear-law notation as
\begin{equation}\label{eq:strict-witness-convention}
                         U(x,y)=V\,T(Fx,Qy).
\end{equation}
Its coefficient-tensor site maps are $F^{\mathsf t},Q^{\mathsf t},V$.

\subsection{The ideal-divisor obstruction}
More generally, let $K$ be a number field with maximal order $S$, and let $P$
be a fractional ideal, and let $r\ge2$ and $0\ne w\in S$. Consider
\begin{equation}\label{eq:scalar-action-laws}
 \begin{aligned}
 T:S\times S^r&\longrightarrow S^r,&(x,y)&\longmapsto xy,\\
 U_w:P\times S^r&\longrightarrow P^{\oplus r},&(x,y)&\longmapsto wxy.
 \end{aligned}
\end{equation}

\begin{proposition}\label{prop:scalar-divisor}
An integral conversion $T\to U_w$ exists if and only if an integral ideal
divisor of $(w)$ has class $[P]$. Local integral conversions exist at every
prime.
\end{proposition}
\begin{proof}
Every rational conversion has the form
$F=a\sigma$, $Q=M\sigma$ and $V=m_wQ^{-1}m_{a^{-1}}$, where
$a\ne0$, $M\in\GL_r(K)$ and $\sigma\in\Aut_{\Q}(K)$.
Indeed, set $a=F(1)$ in the conversion identity and eliminate $V$ to obtain
$Q^{-1}m_{a^{-1}F(x)}Q=m_x$. Faithfulness of the scalar algebra forces the
same field automorphism in $F$ and $Q$ and gives their stated semilinear
forms. Integrality requires $a\sigma(P)\subseteq S$ and $M\in M_r(S)$;
integrality of $V$ then gives
\begin{equation}\label{eq:scalar-ideal-sandwich}
 \sigma(w)S^r\subseteq aM\sigma(P)^{\oplus r}
                       \subseteq(a\sigma(P))^{\oplus r}.
\end{equation}
Consequently applying $\sigma^{-1}$ yields an ideal between $(w)$ and $S$
with class $[P]$. Conversely, if $(w)\subseteq aP\subseteq S$, take
$F=m_a$, $Q=I$ and $V=m_{w/a}$. These maps are integral on the indicated
lattices and satisfy the conversion equation. A local generator $q_p$
of $P_p$ gives local arrows by $F=m_{q_p^{-1}}$, $Q=I$ and $V=m_{wq_p}$.
\end{proof}

Return to $t^2=-5$ and set $r=2,w=t$. Let $Y$ be $t$ times the standard
scalar action, and write $U_1$ for the unweighted action on $P$.
In the bases above the coefficient slices are
\begin{equation}\label{eq:strict-scalar-slices}
\begin{aligned}
 T&=(I_4,D_2(J)),&Y&=(D_2(J),-5I_4),\\
 U_1&=(D_2(C),D_2(D)),&
 U&=\left(
 D_2\begin{pmatrix}-1&-5\\2&0\end{pmatrix},
 D_2\begin{pmatrix}-3&0\\1&-5\end{pmatrix}\right).
\end{aligned}
\end{equation}
Both $T$ and $U_1$ have primitive contractions. Both $Y$ and $U$ have
flattening Smith lists
\begin{equation}\label{eq:strict-scalar-smith}
                         (1,5),\qquad(1,1,5,5),\qquad(1,1,5,5).
\end{equation}
Explicit local arrows $T\to U$ are
\begin{equation}\label{eq:strict-local-arrows}
 (F,Q,V)=
 \begin{cases}
 (E/3,I_4,D_2(DJ)),&p=2,\\
 (B,I_4,D_2(CJ/2)),&p\ne2.
 \end{cases}
\end{equation}
The identities follow from $BC=2I_2$, $ED=3I_2$ and the multiplication
relations. The indicated maps are local isomorphisms except at $5$, where
the output map is nonunimodular. Omitting $J$ from the output blocks gives
local isomorphisms $Y\to U$ and $T\to U_1$.
The ideal $(t)$ is prime of norm five, so its only integral ideal divisors
are $S$ and $(t)$, both principal. Since $P$ is nonprincipal,
Proposition~\ref{prop:scalar-divisor} rules out any global arrow $T\to U$.
By contrast, the weights $2$ and $1+t$ give global arrows because $P$
divides both principal ideals.

\subsection{The entire finite fibre}
\begin{theorem}[A nine-point local domain with empty source fibre]
\label{thm:strict-scalar}
For the tensors in \eqref{eq:strict-scalar-slices}, each of $Y,U$ has
$128$ separate site-lattice tuples and $22$ jointly compatible tuples.
Both local domains $\mathcal E_T^{\mathrm{loc}}(Y)$ and
$\mathcal E_T^{\mathrm{loc}}(U)$ have cardinality $9$. The obstruction
map for $Y$ is constant with value $[T]$; the map for $U$ is constant
with value $[U_1]\ne[T]$. Hence the numbers of global conversion classes
modulo source automorphisms are respectively $9$ and $0$.
\end{theorem}
\begin{proof}
Only the prime $5$ contributes image-lattice choices. Work first with $Y$.
Its contraction quotients are $\F_5,\F_5^2,\F_5^2$, with missing coordinate
sets $\{1\},\{1,3\},\{0,2\}$, respectively, indexing from zero.
Represent the constraints on the last two quotients by subspaces
$A,B'\subseteq\F_5^2$. There are $2\cdot8\cdot8=128$ separate tuples.
If the first site is constrained, the second slice becomes $-I_4$, so
integrality forces both other constraint spaces to vanish. This gives one
compatible tuple, whose three contractions are primitive.

If the first site is unconstrained, the only doubly divided coefficients
come from the first slice and have numerator $-5\beta\alpha^{\mathsf t}$.
Thus joint integrality is precisely
\begin{equation}\label{eq:strict-orthogonality}
                              B'\subseteq A^\perp.
\end{equation}
For $\dim A=0,1,2$, the numbers of pairs are respectively $8,6\cdot2,1$.
Together with the first-site case, this gives $22$ compatible tuples.

Primitivity at the two module sites is equivalent to $B'=A^\perp$.
Here is a direct rank check. After a module-coordinate basis change over
$\Z_5$, an orthogonal pair of constraint spaces is represented by disjoint
coordinate subsets of sizes $a,b$. A module coordinate constrained on
one side has first-slice block $\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$,
which is invertible modulo five. An unconstrained coordinate retains
$J$ in the first slice and a zero second slice modulo five, leaving both
module flattenings deficient. Hence every coordinate must be constrained
on exactly one side, so $a+b=2$, equivalently $B'=A^\perp$.
In that case the second slice has a unit diagonal entry, independent of
the off-diagonal first slice, so the first contraction is primitive too.
There are eight such pairs, and one first-site tuple. Their site index
exponents and multiplicities are
\begin{equation}\label{eq:strict-nine-profiles}
 (1,0,0):1,\qquad(0,0,2):1,\qquad(0,1,1):6,\qquad(0,2,0):1.
\end{equation}

All nine tuples are attained globally by arrows $T\to Y$ and by arrows
$U_1\to U$. Use either $F=m_t,Q=I,V=I$, or $F=I$, $Q=M$ and
$V=tM^{-1}$, where
\begin{equation}\label{eq:strict-nine-witnesses}
 M=I_2,\quad tI_2,\quad
 \begin{pmatrix}1&k\\0&t\end{pmatrix}\ (0\le k<5),\quad
 \begin{pmatrix}0&1\\t&0\end{pmatrix}.
\end{equation}
Here $M$ acts on the two module coordinates; on the negative target the
output acts on the actual ideal module. All entries of $tM^{-1}$ lie in
$S$. The six middle images are distinct modulo five, and the remaining
three have different index profiles. Thus these witnesses exhaust all
primitive reconstructed cases. They are locally isomorphic to $T$,
since $U_1$ is so. Conversely local isomorphism to $T$ forces primitive
contractions, so no other tuple belongs to either local domain.
Local isomorphisms $Y\simeq U$ transport the counts and Smith tests.
Every positive reconstruction is globally isomorphic to $T$, and every
negative reconstruction to $U_1$. Finally $U_1\not\simeq T$ follows from
Proposition~\ref{prop:scalar-divisor} with $w=1$. This proves the complete
fibre statements.
\end{proof}

The two targets also admit equal coordinate heights. Put
\begin{equation}\label{eq:strict-height-change}
 L=\begin{pmatrix}1&1\\1&0\end{pmatrix},\qquad
 R=\begin{pmatrix}1&0\\-1&1\end{pmatrix}.
\end{equation}
Transform $U$ by $(F,Q,V)=(R,I_4,D_2(L))$ to $U^\sharp$.
Its repeated blocks are
\begin{equation}\label{eq:strict-height-blocks}
 \begin{pmatrix}3&0\\2&-5\end{pmatrix},\qquad
 \begin{pmatrix}-2&-5\\-3&0\end{pmatrix},\qquad
                 \|Y\|_F^2=\|U^\sharp\|_F^2=152.
\end{equation}
These are unimodular changes, so they preserve the entire obstruction
fibre and the local isomorphism type.

\subsection{A specified optimal catalyst}
\begin{proposition}\label{prop:small-catalyst}
The strict scalar-action obstruction admits an exact integral catalyst of
site format $(2,1,2)$ and product dimension four. No nonzero integral
catalyst of smaller product dimension gives a conversion $T\to U$.
\end{proposition}
\begin{proof}
Take the identity-matrix auxiliary on the first and third sites.
The matrix $H=Q_0$ from Section~\ref{sec:four-classes}, with integer
coordinate matrix \eqref{eq:R0}, is an isomorphism
$S^2\to P\oplus P$. After regrouping the paired tensor, the source law
is the outer product $(x,y)\mapsto xy^{\mathsf t}$ on $S^2\times S^2$;
the target law is $(x,y)\mapsto txy^{\mathsf t}$ on
$(P\oplus P)\times S^2$, with output $P^{2\times2}$.
Use backward first-input map $H^{-1}$, second-input identity, and the
output map applying $tH$ to each column. They are integer maps, and
\begin{equation}\label{eq:strict-catalyst-identity}
                    (tH)\bigl((H^{-1}x)y^{\mathsf t}\bigr)
                            =txy^{\mathsf t}.
\end{equation}
Their coefficient-tensor maps are the transpose of the first backward
map, the identity, and the stated output map, in accordance with
\eqref{eq:strict-witness-convention}. This gives exact return of the
specified auxiliary array.

A nonzero auxiliary of product dimension below four has at most one
nonsingleton site. An integer unimodular basis change makes it $g e_1$
at that site (choosing any site if all are singleton), with $g\ne0$,
and the standard scalar at all other sites.
Compose any proposed paired witness at each site with coordinate inclusion
of $e_1$ and coordinate projection onto $e_1$. The resulting integer
maps $f_i$ satisfy $(\bigotimes_i f_i)(gT)=gU$. The ambient tensor
lattices are torsion-free, so cancellation of $g$ gives an uncatalyzed
integer conversion $T\to U$, which was excluded above.
\end{proof}

\section{Comparison with adelic tensor functionals}\label{sec:p3-adelic}

The finite image family measures information which numerical tensor
functionals can fail to retain. Nevertheless, the local image lattices
give a quantitative bound on the change in the adelic comparison loss.
We use the simultaneous comparison theorem of
\cite[Definition~1.2 and Theorem~1.3]{OpenAI}, in the arithmetic
tensor geometry setting of \cite{OpenAIATG}. All logarithms in this
section are natural. Tensors are nonzero, have fixed labelled sites,
and are given in integral coordinate bases of their saturated effective
support lattices. Fix a placement of the sites
in the plane; coincident sites may be grouped.

The coefficient field of the comparison theorem is
\(\overline{\mathbb Q}\). Its geometric functional \(H\) uses the
trivial valuation. A local functional \(P_{v,\lambda}\), for a place
\(v\mid p\) and \(\lambda>0\), uses the valuation
\(-\lambda\log|\cdot|_v\), normalized by \(|p|_v=p^{-1}\).
Values add under tensor product, integral maps at occupied points do
not increase values, and a direct sum obeys the soft-maximum rule with
the normalized mean width of its occupied points. In particular,
\begin{equation}\label{eq:p3-scalar-value}
 P_{v,\lambda}(cT)
   =P_{v,\lambda}(T)+\lambda\log|c|_v
       \qquad(c\in\overline{\mathbb Q}^{\times}).
\end{equation}

Choose once and for all a geometric functional and the probability
laws supplied by the simultaneous comparison theorem. At each prime,
one law on pairs \((v,P_1)\) induces all scales by
\(P_\lambda(T;\mathbf x)=\lambda P_1(T;\mathbf x/\lambda)\).
The same law is used for every tensor being compared. Define
\begin{equation}\label{eq:p3-loss-definition}
 \mathcal L_\lambda(T)
   =\sum_p\mathbb E_{\lambda,p}
       [H(T)-P_{v,\lambda}(T)].
\end{equation}
For nonzero integral tensors the cited theorem gives, pointwise on
the entire support of each law and simultaneously for all tensors,
\begin{equation}\label{eq:p3-base-comparison}
 P_{v,\lambda}(T)\le H(T),\qquad
 0\le\mathcal L_\lambda(T)\le\lambda h_\infty(T).
\end{equation}
Here, for a number field \(K\) containing the coefficients,
\(h_\infty(T)=[K:\mathbb Q]^{-1}
\sum_{\sigma:K\hookrightarrow\mathbb C}\log\|\sigma T\|_{\mathrm F}\).
For the rational integral tensors of this paper it is
\(\log\|T\|_{\mathrm F}\). This is a coordinate height, and is not
invariant under integral changes of basis.

\subsection{Algebraic witnesses for local conversions}

A local conversion has coefficients in \(\mathbb Q_p\), whereas the
functionals above have algebraic coefficients as their domain. The
following lemma supplies the required exact witnesses.

\begin{lemma}[Preserving the complete local image]\label{lem:p3-algebraic-witness}
Let \(X,Y\) be concise rational tensors of the same format, and let
\(F=(F_i)\) be a conversion over \(\mathbb Q_p\) with invertible site
maps. Fix an algebraic closure of \(\mathbb Q_p\) and an embedding of
\(\overline{\mathbb Q}\) into it for the intersection below. There is an arbitrarily close conversion \(\widetilde F\) whose
entries lie in \(\mathbb Q_p\cap\overline{\mathbb Q}\). It may be
chosen so that, in the fixed coordinate bases,
\begin{equation}\label{eq:p3-fixed-local-image}
 \widetilde F_i\mathbb Z_p^{n_i}
       =F_i\mathbb Z_p^{n_i}\qquad\text{for every }i.
\end{equation}
Thus integral maps, integral inverses, and the complete Smith lists
can all be retained. For any specified place \(v\mid p\) of
\(\overline{\mathbb Q}\), the witness can be interpreted as a tuple
over \(\overline{\mathbb Q}\) with the same properties at \(v\).
\end{lemma}

\begin{proof}
Inside \(\prod_i\operatorname{GL}_{n_i}\), consider the transporter
defined over \(\mathbb Q\) by \((\bigotimes_i g_i)X=Y\). After a
geometric base extension it is a torsor under the stabilizer of \(X\).
Algebraic groups in characteristic zero are smooth, without a
connectedness assumption \cite[Theorem~2.9]{MilneGroups}.
Hence this transporter is smooth at \(F\).
The smoothness criterion gives an \'etale coordinate chart over
\(\mathbb Q\) on an open neighbourhood of \(F\): choose an invertible
Jacobian minor in an affine presentation over \(\mathbb Q\), and the
complementary coordinate functions as a map to affine space. The induced map on \(\mathbb Q_p\)-points is a local
homeomorphism \cite[Lemma~5.3]{Conrad}. Choose rational coordinate
values in its image, arbitrarily close to the original values. Their
lift lies in a zero-dimensional fibre of a scheme of finite type over
\(\mathbb Q\); its coordinates are consequently algebraic over
\(\mathbb Q\). The lifted point still satisfies the tensor equation
exactly.

The neighbourhood may be chosen small enough that
\begin{equation}\label{eq:p3-nearby-image}
 F_i^{-1}(\widetilde F_i-F_i)\in pM_{n_i}(\mathbb Z_p)
       \qquad\text{for every }i.
\end{equation}
Then \(\widetilde F_i=F_iU_i\) with
\(U_i\in I+pM_{n_i}(\mathbb Z_p)\subseteq
\operatorname{GL}_{n_i}(\mathbb Z_p)\), proving
\eqref{eq:p3-fixed-local-image}. Finally, choose an embedding
\(\overline{\mathbb Q}\hookrightarrow\overline{\mathbb Q}_p\)
inducing the prescribed place. Its image contains every element of
\(\mathbb Q_p\) algebraic over \(\mathbb Q\), so the lifted witness
pulls back to the required coefficient field.
\end{proof}

This argument approximates by algebraic points. It requires neither
rational weak approximation on a transporter nor continuity of a
tensor functional in its coefficients.

\begin{proposition}[Invariance on a genus]\label{prop:p3-measurement-invariance}
For concise equal-format rational tensors, a local integral
conversion \(X\to Y\) at \(p\) implies
\(P_{v,\lambda}(Y)\le P_{v,\lambda}(X)\) for every \(v\mid p\)
and every local tensor functional of scale \(\lambda\). Local
integral isomorphism gives equality. Rational isomorphism gives
\(H(X)=H(Y)\). Consequently, tensors in one integral genus have
identical geometric values, all local values, and all losses
\(\mathcal L_\lambda\) for the fixed simultaneous comparison laws.
\end{proposition}

\begin{proof}
An equal-format conversion between full-support tensors has invertible
site maps. Apply Lemma~\ref{lem:p3-algebraic-witness} and integral
monotonicity, in both directions for an isomorphism. At the trivial
valuation rational maps and their inverses are integral. If sites
coincide, their maps combine into an integral map at that point.
The final assertion follows by equality of the integrands under the
same probability laws.
\end{proof}

\subsection{The local conversion profile}

For a local integral conversion \(F:X\to Y\), write its Smith
exponents at site \(i\) as
\(0\le a_{i,1}\le\cdots\le a_{i,n_i}\), and put
\(e_i(F)=a_{i,n_i}\). Whenever local conversions exist, define
\begin{equation}\label{eq:p3-local-profile}
 \kappa_p(X,Y)=\min_F\sum_i e_i(F),\qquad
 K_{\mathrm{loc}}(X,Y)=\sum_p\kappa_p(X,Y)\log p.
\end{equation}
The possible Smith lists are exactly those of the inclusions of
feasible local image lattices into the target lattices. Thus the
minimum is over a finite family, and the finite image enumeration
and the local isomorphism tests determine it.

\begin{theorem}[Quantitative adelic comparison]\label{thm:p3-adelic-profile}
Let \(X,Y\) be nonzero full-support integral tensors with the same
effective format. Suppose that they are rationally isomorphic and
that \(X\to Y\) is possible over \(\mathbb Z_p\) for every prime
\(p\). For every labelled placement and every \(\lambda>0\),
\begin{equation}\label{eq:p3-pointwise-bound}
 0\le P_{v,\lambda}(X)-P_{v,\lambda}(Y)
       \le\lambda\kappa_p(X,Y)\log p\qquad(v\mid p),
\end{equation}
and the finite quantity \(K_{\mathrm{loc}}\) satisfies
\begin{equation}\label{eq:p3-adelic-bound}
 0\le\mathcal L_\lambda(Y)-\mathcal L_\lambda(X)
   \le\lambda K_{\mathrm{loc}}(X,Y)
   \le\lambda\log\prod_i\frac{\delta_i(Y)}{\delta_i(X)}.
\end{equation}
In particular,
\begin{equation}\label{eq:p3-height-bound}
 \mathcal L_\lambda(Y)\le
 \lambda\min\{h_\infty(Y),h_\infty(X)+K_{\mathrm{loc}}(X,Y)\}.
\end{equation}
\end{theorem}

\begin{proof}
Fix a local conversion \(F\) and a place \(v\mid p\).
Lemma~\ref{lem:p3-algebraic-witness} replaces it by an algebraic
witness with the same Smith exponents. Write \(e_i=e_i(F)\).
The matrices \(p^{e_i}F_i^{-1}\) are integral at \(v\), and
\begin{equation}\label{eq:p3-inverse-clearing}
 \left(\bigotimes_i p^{e_i}F_i^{-1}\right)Y
        =p^{\sum_i e_i}X.
\end{equation}
Monotonicity applied to \(F\) gives \(P(Y)\le P(X)\).
Applied to \eqref{eq:p3-inverse-clearing}, together with
\eqref{eq:p3-scalar-value}, it gives
\(P(X)-\lambda(\sum_i e_i)\log p\le P(Y)\).
Minimizing proves \eqref{eq:p3-pointwise-bound}.

The contraction-lattice chain yields, at every site,
\begin{equation}\label{eq:p3-index-local-bound}
 e_i(F)\le
 v_p[L_i(Y)\otimes\mathbb Z_p:F_i(L_i(X)\otimes\mathbb Z_p)]
 \le v_p\delta_i(Y)-v_p\delta_i(X).
\end{equation}
Indeed, the middle index is the sum of the Smith exponents.
Furthermore \(D_i(Y)\otimes\mathbb Z_p\subseteq
F_i(D_i(X)\otimes\mathbb Z_p)\), while the index of the latter
lattice in the image of \(L_i(X)\) is
\(p^{v_p\delta_i(X)}\). Multiplicativity of indices gives the
second inequality. Thus every \(\delta_i(Y)/\delta_i(X)\) is a
positive integer, \(\kappa_p\) vanishes outside finitely many
primes, and summing \eqref{eq:p3-index-local-bound} gives the last
inequality of \eqref{eq:p3-adelic-bound}.

Rational isomorphism gives \(H(X)=H(Y)\). Therefore the difference
of the two loss integrands is exactly \(P(X)-P(Y)\), under the
same law at each prime. Both loss series are finite by
\eqref{eq:p3-base-comparison}; the series of their differences is
supported at only finitely many primes. Taking expectations and
summing \eqref{eq:p3-pointwise-bound} proves the remaining
inequalities. Applying \eqref{eq:p3-base-comparison} separately to
\(X\) and \(Y\) proves \eqref{eq:p3-height-bound}.
\end{proof}

No height bound on the approximating local matrices enters this
proof. The height in \eqref{eq:p3-height-bound} belongs to the two
original integral tensors in their specified coordinate bases.

For the weighted composition tensors of Section~\ref{sec:composition},
the profile has a direct arithmetic expression. With
\(E_p=E\otimes\mathbb Q_p\), \(S_p=S\otimes\mathbb Z_p\),
and ramification indices \(e_{\mathfrak p}\), it is
\begin{equation}\label{eq:p3-composition-profile}
 \kappa_p(T_{X,u},T_{Y,v})=
 \min_{\substack{\tau\in\operatorname{Aut}_{\mathbb Q_p}(E_p)\\
                  \tau(v)/u\in S_p}}
 \max_{\mathfrak p\mid p}
 \left\lceil\frac{\operatorname{ord}_{\mathfrak p}(\tau(v)/u)}
                    {e_{\mathfrak p}}\right\rceil.
\end{equation}
To see this, choose one index at each of the three vertices. The
three exponents in Proposition~\ref{prop:composition-smith} add to
\(\operatorname{ord}_{\mathfrak p}(\tau(v)/u)\). Their largest integer Smith
exponents therefore have sum at least the displayed maximum.
Taking all normalized chain exponents to be zero places the entire
ratio on the output and attains this bound. The minimum ranges over
actual local algebra automorphisms; they need not be the localizations
of one global automorphism. The global class equations can prevent
these local minima from being realized by the specified source.

\subsection{The information missing from the measurements}

For related local-class gluing and fixed-height prime-deletion
phenomena, see \cite[Proposition~4.1 and Theorem~4.2]{Bronder}.
Here the remaining information is the integral source class selected
by a compatible conversion image.

\begin{corollary}\label{cor:p3-measurements-incomplete}
Let \(X,Z\) be nonisomorphic members of one integral genus. Then
they have identical geometric and local tensor-functional values,
and identical simultaneous expected losses, but no integral
conversion \(X\to Z\) exists. Thus these numerical measurements
do not determine the exact global conversion relation.
\end{corollary}

\begin{proof}
The equality of measurements follows from
Proposition~\ref{prop:p3-measurement-invariance}. Local integral
isomorphism gives \(\delta_i(X)=\delta_i(Z)\) for every \(i\).
If an integral conversion existed, its image index at each site
would divide \(\delta_i(Z)/\delta_i(X)=1\). Every site map would
then be unimodular, contrary to the choice of \(X,Z\).
\end{proof}

Corollary~\ref{cor:fixed-catalyst-separation} supplies explicit
instances with equal coordinate heights as well. The scalar-action
example of Section~\ref{sec:strict} gives a complementary phenomenon:
with a fixed source, two targets have identical full measurement
data and height, but only one is reachable. Its local profile has
\(K_{\mathrm{loc}}=\log 5\). Grouping the two input sites together
and placing the output at distance \(s>0\), the nonzero singular
divisors are two copies of \(1\) and two of \(5\). The direct-sum
rule therefore gives the same positive gap for both targets,
\(s\log(2/(1+5^{-\lambda/s}))\), at the prime \(5\), and zero at
other primes. The numerical gap does not identify the source class
in the finite obstruction fibre of Theorem~\ref{thm:finite-obstruction}.

For a specified nonzero catalyst, additivity cancels its geometric
and local values in a numerical conversion inequality. It does not
cancel the global arithmetic obstruction for the paired tensors.
The complete obstruction constructed above retains this information
through compatible image lattices and their integral isomorphism
classes.

\section{Scope and comparison with related results}\label{sec:scope}

The finite image-lattice theorem is independent of semistability, a known
stabilizer, or a multiplication interpretation. For example, the concise
null-cone tensor $e_{211}+e_{121}+e_{112}$ has primitive contractions and
still has only unimodular integral self-conversions. Its proof uses full
effective ranks, not geometric stability. Conversely, the finiteness of
effective image placements does not control arbitrary extensions on unused
ambient directions.

\subsection{What is supplied by the finite reduction}
Classical arithmetic orbit theory supplies the terminating isomorphism
test. Our finite decomposition supplies its entire list of conversion
candidates, the correspondence of witnesses, and the source-automorphism
fibres. Integral tensor isomorphism itself was already known to be decidable;
the modern account in \cite{GQSS} explicitly recalls that classical fact.
The present statement neither replaces that algorithm nor analyzes its
running time.

Similarly, Borel's finite adelic class set and the cohomological treatment
of lattice genera are established inputs~\cite{Borel,ArenasCarmona}.
The obstruction here is the finite map from compatible images to that
class set, with the original source as a distinguished class. It supplies
the exact number of source-automorphism orbits in each feasible fibre.
We do not infer an effective enumeration of an arbitrary whole genus from
its finiteness.

The ideal-class interpretation of integer arrays has substantial
precedents: Bhargava's higher composition laws, Wood's parametrizations,
and the Latimer--MacDuffee correspondence~\cite{Bhargava,BhargavaII,Wood,
LatimerMacDuffee,Taussky}. Marseglia's algorithms concern fractional ideals,
ideal-class monoids and local ideal types~\cite{Mar20,Mar25}.
For projective vertex modules over a maximal order, the genus and
rectangular amplification map already appear in
\cite[Section~6.10, equation~(6.48)]{LiuLiuP9}. Here they are recalled to
express the new nonunimodular conversion question: the ordered-chain
application imposes three simultaneous Hom-lattice inclusions and all
three determinant-class equations and gives every local Smith profile.
It permits arbitrary rational coordinate mixing within this scope.
General compatible lattices, composition networks and unrestricted
stabilization are different questions.

\subsection{The quantifiers in nearby conversion problems}
Alasmari studies integral restrictions of diagonal tensors, including a
three-site local--global result when the source has at least $2r-1$ nonzero terms
and the target has $r\ge2$ terms~\cite[Theorem~1.1]{Alasmari}.
That work also provides equal-rank local--global counterexamples
\cite[Theorem~1.11]{Alasmari}. The mere existence of such a counterexample
is therefore not our novelty claim. Our structure theorem treats arbitrary
concise tensors of equal effective format, and the strict example computes
every locally feasible image and its global class.

Ganz studies rank and subrank over subrings of the rationals in regimes
allowing changes of effective format~\cite{Ganz}. Barez studies existence
of unrestricted finite catalysts, with distinct field and ring input
regimes~\cite{Barez}. These are not the finite specified-catalyst problem
of Corollary~\ref{cor:decidable-models}. A decision procedure for every
fixed auxiliary tensor supplies no terminating search over all auxiliary
dimensions.

When one effective site rank drops, the inclusion chain still bounds
the image lattices, but the map from a source site to its image can have
a kernel. The crucial conversion of that map into an isomorphism fails.
For example the surjections $(x,z)\mapsto x+tz$ from $\Z^n\oplus\Z$
to $\Z^n$, where $t\in\Z^n$ and $n\ge1$, have the same image and
different primitive rank-one kernels.
This is an example of lattice maps, not a claim that all these maps are
conversions between a particular fixed pair of tensors. It proves neither
decidability nor undecidability of the rank-dropping conversion problem.
In particular, the case of exactly one effective rank decreasing by one
is left untreated here; we make no claim that a failure of this proof
identifies a universal decidability threshold.

\paragraph{Acknowledgements.}
The authors acknowledge ChatGPT Pro for assistance with mathematical
development, critical proof review, source comparison, exact finite
calculations, and preparation of the manuscript.

\end{document}